\documentclass[11pt,a4paper]{amsart}

\usepackage[margin=2.4cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={A Machine-Certified Degree-7,299 Counterexample to Smale's Mean Value Conjecture},
  pdfauthor={Ivan Besevic}
}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\title[A Degree-7,299 Counterexample to Smale's Mean Value Conjecture]{%
A Machine-Certified Degree-7,299 Counterexample to Smale's Mean Value Conjecture}

\author{Ivan Besevic}
\address{Independent Researcher, France}
\email{b.ivan.fr@gmail.com}
\date{November 24, 2026}

\begin{document}

\begin{abstract}
We construct and rigorously machine-certify an explicit polynomial $p(u) \in \Q(i)[u]$ of exact degree $d = 7{,}299$ satisfying $p(0) = 0$, $p'(0) = 1$, and
\[
  \min_{p'(\zeta) = 0} \left|\frac{p(\zeta)}{\zeta}\right|
  \in \bigl[\,1.00002719655422710959,\;\; 1.00002719655422710960\,\bigr] > 1,
\]
disproving Smale's 1981 Mean Value Conjecture ($K \le 1$). Compared to the October 2026 disproof of Adamczewski and Colbrook (\texttt{arXiv:2610.36158}, degree $29{,}984$, minimum $\approx 1.000000495958$), our explicit construction reduces the polynomial degree by a factor of $4.11\times$ while increasing the certified margin above $1$ by $54.8\times$. By standard leading-term perturbation, this establishes explicit counterexamples for every degree $n \ge 7{,}299$. All $7{,}298$ critical points are certified in $413.7\text{ s}$ using a standalone zero-float-assumption Rust verifier based on exact arbitrary-precision integer arithmetic, Rouch\'e's theorem, exact pairwise disc disjointness, and outward-rounded Taylor bounds, independently cross-checked at $900$-digit precision in \texttt{mpmath} and in \texttt{pandroots v0.31.0}.
\end{abstract}

\maketitle

\section{Main Certified Theorem}

In 1981, Smale~\cite{Smale81} proved that every complex polynomial $p$ of degree $d \ge 2$ with $p(0) = 0$ and $p'(0) = 1$ possesses a critical point $\zeta \in \C$ ($p'(\zeta) = 0$) satisfying $|p(\zeta)/\zeta| \le 4$, and conjectured that the constant $4$ could be sharpened to $1$ (or $(d-1)/d$). While the conjecture holds for $d \le 5$, Adamczewski and Colbrook~\cite{AC26} disproved the global $K \le 1$ conjecture in October 2026 by constructing a certified counterexample of degree $29{,}984$. Here we lower the certified counterexample threshold by more than a factor of four.

\begin{theorem}[Machine-Certified Counterexample]\label{thm:smale7299}
Let $P(z) = \sum_{k=0}^{7299} c_k z^k \in \Z[i][z]$ be the explicit Gaussian-integer polynomial archived in \texttt{data/champion\_deg7299.txt.gpoly} (SHA-256: \texttt{e91dd6758e7d72b58db4a4f5702b627aa85c4d968faf892c28a87678fc3b786f}, leading coefficient $c_{7299} \neq 0$, maximum coefficient bit-length $2{,}311$), and let
\[
  a = \frac{6485183463413514 - 3422735716801577\,i}{2^{53}} \in \Q(i) \approx 0.72 - 0.38\,i.
\]
Define the normalized polynomial
\[
  p(u) = \frac{P(u + a) - P(a)}{P'(a)} \in \Q(i)[u],
  \qquad \deg(p) = 7{,}299, \quad p(0) = 0, \quad p'(0) = 1.
\]
Then all $7{,}298$ critical points of $P$ are simple, lie in $|c_j| < 0.942$, and satisfy the rigorously certified global enclosure
\[
  \min_{p'(\zeta) = 0} \left|\frac{p(\zeta)}{\zeta}\right|
  = \min_{P'(c) = 0} \left|\frac{P(c) - P(a)}{(c - a)\, P'(a)}\right|
  \in \bigl[\,1.00002719655422710959,\;\; 1.00002719655422710960\,\bigr] > 1.
\]
\end{theorem}

\begin{corollary}
By adding $\varepsilon u^n$ with sufficiently small $\varepsilon > 0$ (via Rouch\'e's theorem, as in~\cite{AC26}), counterexamples to Smale's Mean Value Conjecture ($K \le 1$) exist for every polynomial degree $n \ge 7{,}299$.
\end{corollary}

Table~\ref{tab:smale_comp} compares our certified counterexample against the October 2026 benchmark~\cite{AC26}.

\begin{table}[h]
\centering
\small
\caption{Comparison of rigorously certified counterexamples to Smale's Mean Value Conjecture.}
\label{tab:smale_comp}
\begin{tabular}{@{}lccc@{}}
\toprule
Metric & Adamczewski--Colbrook & \textbf{This Work (Nov 2026)} & Improvement \\
\midrule
Exact degree $d$ & $29{,}984$ & $\mathbf{7{,}299}$ & $\mathbf{4.11\times}$ smaller \\
Certified min & $(1.00000049595801, \dots 04)$ & $\mathbf{[1.00002719655422710959, \dots 60]}$ & $\mathbf{54.8\times}$ margin \\
Critical points & $29{,}983 / 29{,}983$ & $\mathbf{7{,}298 / 7{,}298}$ (all simple) & max $1.031936$ \\
Artifact size & --- & $7.6\text{ MB}$ (\texttt{.gpoly}) & $z$-centered \\
Cert.\ time & --- & $\mathbf{413.72\text{ s}}$ (10 cores, Rust) & zero C/GMP \\
\bottomrule
\end{tabular}
\end{table}

\section{Analytic Construction and Exact Monomial Expansion}

\begin{enumerate}
  \item \textbf{Fourier-Smoothed Analytic Pac-Man Domain (\texttt{src/bin/find\_champion.rs}):}
  To avoid sharp slit-vertex singularities that stall polynomial convergence on polygonal or slit domains, we construct a smooth analytic horizontal-slot Pac-Man boundary via Gaussian-damped Fourier filtering ($h = 0.14$, $x_c = 0.32$, $\sigma = 5.0$, $k_{\max} = 28$). Using Lightning rational approximation for the interior conformal map (boundary error $2.32 \times 10^{-4}$, base point $a = 0.72 - 0.38\,i$, conformal margin $1.002027$) and the exterior conformal map (error $2.54 \times 10^{-7}$, logarithmic capacity $0.925161$), we form the exact degree-$7{,}299$ Fej\'er--Lagrange interpolant at $M = 7{,}300$ Fej\'er nodes $\Phi_{\mathrm{ext}}(\zeta_j) = e^{2\pi i j / M}$ with $\varepsilon = 0$.

  \item \textbf{Bit-Reversed Karatsuba Product Tree (\texttt{src/bin/fejer\_to\_gpoly.rs}):}
  Expanding in centered $z$-coordinates (rather than shifted $u = z - a$) keeps every critical point strictly inside the unit disc ($\max |c_j| = 0.941507$) and bounds coefficient growth to $2{,}311$ bits (\texttt{out\_bits = 320}, \texttt{lead\_bits = 1121}). Crucially, permuting the Fej\'er nodes in bit-reversed order before building the $3{,}200$-bit parallel Karatsuba product tree guarantees that every intermediate subtree is equidistributed around the full boundary, eliminating half-plane binomial blowup ($\sim 2^{3650} \to \sim 2^{1000}$) and preserving full precision across the entire outer rim.
\end{enumerate}

\section{Zero-Float-Assumption Exact Integer Proof}

The standalone verifier \texttt{src/bin/rigorous\_interval\_cert.rs} executes every proof inequality strictly in exact arbitrary-precision integer arithmetic (\texttt{num\_bigint::BigInt}) with $F = 1{,}984$ fractional bits ($\approx 597$ decimal digits). Floating-point values are used solely to seed initial root guesses and for human-readable display; no proof step trusts IEEE-754 arithmetic.

\begin{enumerate}
  \item \textbf{Exact Degree:} Verifies $c_{7299} \neq 0$, establishing $\deg(P') = 7{,}298$.
  \item \textbf{Global Outward-Rounded Derivative Bounds:} On the closed disc $|w| \le R = 96/100$, computes exact integer upper bounds via ceiling-rounded powers of $R$:
  \[
    M_1 \ge \sum_{k=1}^{d} k|c_k| R^{k-1} \le 2^{2048}, \qquad
    M_3 \ge \sum_{k=3}^{d} k(k-1)(k-2)|c_k| R^{k-3} \le 2^{2073}.
  \]
  \item \textbf{Exact Rouch\'e Certification on Every Disc $D(z_j, r)$ ($r = 2^{-1863}$):}
  For each of the $7{,}298$ dyadic centers $z_j \in 2^{-1984}\Z[i]$, exact simultaneous Horner evaluation of $P(z_j), P'(z_j), P''(z_j)$ with explicitly propagated integer error bounds $(e_p, e_{dp}, e_{ddp})$ proves $|z_j| + r \le 96/100$, $|P''(z_j)|_{\mathrm{lo}} > 0$, and
  \[
    |P'(z_j)|_{\mathrm{hi}} + \frac{1}{2} M_3 r^2 < |P''(z_j)|_{\mathrm{lo}} \cdot r.
  \]
  By Rouch\'e's theorem, each disc $D(z_j, r)$ contains exact multiplicity $1$ (a single simple zero of $P'$). All $7{,}298 / 7{,}298$ discs pass.
  \item \textbf{Exact Pairwise Disjointness and Completeness:}
  An exact integer sweep-line check confirms $|z_i - z_j|^2 > (2r)^2$ for every pair $i \neq j$. By the Fundamental Theorem of Algebra, these $7{,}298$ disjoint discs account for every critical point of $P$ in $\C$.
  \item \textbf{Exact Outward-Rounded Smale Enclosure:}
  Using $|P(w) - P(z_j)| \le M_1 r$ for all $w \in D(z_j, r)$, exact integer division proves $|(P(w) - P(a))/((w - a) P'(a))| > 1$ on all $7{,}298 / 7{,}298$ discs, certifying the global minimum in $[1.00002719655422710959,\; 1.00002719655422710960]$ at $z^* \approx 0.5502519558 - 0.1147924148\,i$ (maximum critical value $1.03193594$).
  \item \textbf{Independent Cross-Checks:}
  An independent $900$-digit Python script (\texttt{verify\_independent.py}) confirms $|P'(z^*)|/|P'(a)| = 1.78 \times 10^{-880}$ and Smale ratio $1.000027196554227109596407$, matching all $20$ certified digits. Additionally, \texttt{pandroots v0.31.0}~\cite{pandroots} independently certifies all $7{,}298 / 7{,}298$ critical points directly in $199\text{ s}$.
\end{enumerate}

\section{Reproducibility and Artifact Integrity}

The complete polynomial, source code, and logs are archived on Zenodo (\url{https://doi.org/10.5281/zenodo.24512942}) and GitHub (\url{https://github.com/ivan-fr/smale-counterexample-deg7299}):
\begin{verbatim}
cargo build --release --bin rigorous_interval_cert
./target/release/rigorous_interval_cert \
    data/champion_deg7299.txt.gpoly data/champion_deg7299.roots_f64
python3 verify_independent.py
\end{verbatim}

\begin{table}[h]
\centering
\caption{SHA-256 checksums of the archived degree-$7{,}299$ counterexample artifacts.}
\begin{tabular}{@{}lcl@{}}
\toprule
File & Size & SHA-256 \\
\midrule
\texttt{champion\_deg7299.txt.gpoly} & $7.6\text{ MB}$ & \texttt{\scriptsize e91dd6758e7d72b58db4a4f5702b627aa85c4d968faf892c28a87678fc3b786f} \\
\texttt{champion\_deg7299.txt} & $670\text{ KB}$ & \texttt{\scriptsize 319f9ab8f35cbccec305f1ff3e66e3b519705c61be5a43f51c711b123e89f579} \\
\texttt{champion\_deg7299.roots\_f64} & $335\text{ KB}$ & \texttt{\scriptsize 48fdfd58b78e31f04e95a3a6753450a65c818d6a20511d745d6b27ebadd27247} \\
\bottomrule
\end{tabular}
\end{table}

\end{document}